\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Monotonicity of Markov type constants}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\one}{\mathbf 1}
\newcommand{\cost}[2]{\langle #1,#2\rangle_\pi}
\title{Monotonicity of Markov type constants}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
If a metric space $X$ has Markov type $p$, then it has Markov type
$q$ with the same constant whenever $1\le q<p<\infty$. Thus
$M_q(X)\le M_p(X)$, answering a question of Naor, Peres, Schramm
and Sheffield. We prove a comparison for nondecreasing concave
functions of the cost that vanish at zero. At each cost threshold
we replace jumps above the threshold by holding at the current state.
\end{abstract}

Let $(X,d)$ be a metric space. Fix points $x_1,\ldots,x_n\in X$, a
probability row vector $\pi$ on $\{1,\ldots,n\}$ and a stochastic
matrix $P$ reversible with respect to $\pi$, so that
$\pi_iP_{ij}=\pi_jP_{ji}$ for all $i,j$. Thus $\pi P=\pi$.
Put $D_{ij}=d(x_i,x_j)$ and write
\[
 \cost{B}{H}=\sum_{i,j=1}^n\pi_i B_{ij} H_{ij}.
\]
Functions of costs, including powers of $D$, act entrywise.
Powers of transition matrices are ordinary matrix powers.

For $1\le p<\infty$, the space $X$ has Markov type $p$ with
constant $K>0$ if, for all such data and all positive integers $t$,
\begin{equation}\label{mt}
  \cost{P^t}{D^p}\le t\cost{P}{(KD)^p}.
\end{equation}
Write $M_p(X)$ for the infimum of admissible $K$, with the infimum
of the empty set taken to be infinity. We use the normalization
of \cite[Definition~1.1]{NPSS}.

In probabilistic terms, start the chain in equilibrium and map state
$i$ to $x_i$. Then \eqref{mt} bounds the $p$th moment of the distance
from the starting point after $t$ steps by $tK^p$ times the one-step
moment. Naor, Peres, Schramm and Sheffield
\cite[Section~8, item~3, p.~22]{NPSS} ask whether one can lower the
exponent, as one can in normed spaces. A direct comparison of moments
leaves a $p$th moment on the right. We will instead truncate both
costs in \eqref{mt} at the same level. On a finite set of costs,
nonnegative linear combinations of such truncations give all the
functions in the following theorem.

\begin{theorem}\label{main}
If $X$ has Markov type $p$ with constant $K$, then for every
nondecreasing concave function $\phi:[0,\infty)\to[0,\infty)$ with
$\phi(0)=0$ we have
\begin{equation}\label{conc}
 \cost{P^t}{\phi(D^p)}
 \le t\cost{P}{\phi((KD)^p)}.
\end{equation}
\end{theorem}

\begin{corollary}\label{mono}
For $1\le q<p<\infty$, every admissible Markov type $p$ constant
is an admissible Markov type $q$ constant. In particular,
$M_q(X)\le M_p(X)$.
\end{corollary}
\begin{proof}
Use $\phi(u)=u^{q/p}$ in \eqref{conc} and take infima.
\end{proof}

Lee \cite[Definition~5.6 and (5.10)]{Lee} replaces jumps out of a
finite vertex set by holding and applies a Markov type estimate to
the restricted walk. Here we suppress jumps according to their
length in $X$. The cutoff is chosen so that the cost of the rejected
jumps exactly completes the truncated one-step moment.

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $a>0$ and write $h_a(u)=\min\{u,a\}$. Set $C=(KD)^p$ and retain
only transitions with cost at most $a$ by setting
\[
 A_{ij}=P_{ij}\one_{\{C_{ij}\le a\}},\qquad
 b_i=\sum_j(P_{ij}-A_{ij}),\qquad Q=A+\operatorname{diag}(b).
\]
The symmetry of $C$ preserves detailed balance for $A$. Adding the
missing mass on the diagonal therefore gives a stochastic matrix $Q$
reversible with respect to the same $\pi$. This construction allows
zero entries of $\pi$ and repeated points.

The entries of $A^t$ give the probabilities of reaching each endpoint
without a rejected jump. Thus $A^t\le P^t$ and $A^t\le Q^t$ entrywise.
The probability of at least one rejection is at most the expected
number of rejections. In matrix notation, with $\one$ the column
vector of ones,
\[
 \pi(P^t-A^t)\one
 =\sum_{k=0}^{t-1}\pi P^k(P-A)A^{t-1-k}\one
 \le t\pi(P-A)\one.
\]
The identity follows by telescoping, and the inequality uses
$\pi P^k=\pi$ and $A^{t-1-k}\one\le\one$. Charge at most $a$ for
each discarded path and bound the remaining contribution by applying
\eqref{mt} to $Q$. This gives
\begin{align*}
 \cost{P^t}{h_a(D^p)}
 &\le \cost{Q^t}{D^p}+a\pi(P^t-A^t)\one\\
 &\le t\cost{Q}{C}+at\pi(P-A)\one\\
 &=t\cost{P}{h_a(C)}.
\end{align*}
Indeed, the added holding probabilities cost zero, while each
discarded transition contributes exactly its mass times $a$ to the
truncated one-step cost. This proves \eqref{conc} for $h_a$.

List the distinct positive entries of $D^p$ and $C$ together as
$u_1<\cdots<u_m$ and set $u_0=0$. If the list is empty, both sides
of \eqref{conc} vanish. Otherwise put
\[
 s_i=\frac{\phi(u_i)-\phi(u_{i-1})}{u_i-u_{i-1}}
 \quad(1\le i\le m),\qquad s_{m+1}=0.
\]
Concavity and monotonicity give $s_1\ge\cdots\ge s_m\ge0$. At every
listed value and at zero,
\[
 \phi(u)=\sum_{i=1}^m(s_i-s_{i+1})h_{u_i}(u).
\]
In fact, the right side vanishes at zero and has slope $s_j$ on
$(u_{j-1},u_j)$. Taking this nonnegative combination of the truncated
inequalities proves \eqref{conc}.
\end{proof}

\paragraph{Formalization.}
The Lean~4 project proves Theorem~\ref{main} and the implication
in Corollary~\ref{mono} with the same constant, using real exponents,
arbitrary metric spaces and finite stochastic matrices.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}